\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype,enumitem,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage[textwidth=152.5mm,textheight=230.3mm,top=33.6mm,headheight=14pt,headsep=9pt,footskip=18pt]{geometry}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{17365F}
\definecolor{accent}{HTML}{165DB3}
\newcommand{\FullTitle}{Sliceness and concordance of a family of nine-stranded pretzel knots}
\newcommand{\AuthorName}{Yukun Ge}
\newcommand{\Institution}{Dyson School of Design Engineering, Imperial College London}
\hypersetup{pdftitle={\FullTitle},pdfsubject={Topological knot concordance modulo doubles},
  pdfauthor={\AuthorName},colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent}
\title{Sliceness and concordance of a family\\of nine-stranded pretzel knots}
\author{\AuthorName\\[2pt]{\small\Institution}}
\date{}
\fancypagestyle{front}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{front}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}
    \vspace{8pt}
    {\large\@author\par}
  \endgroup
  \vspace{2pt}}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\DeclareMathOperator{\Hom}{Hom}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\refdoi}[2]{\href{https://doi.org/#1}{#2}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt,parsep=0pt}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{circleplustext}{2A01}
\fi

\newcommand{\CT}{\mathcal C_{\mathrm{top}}}
\newcommand{\Vtop}{\CT/2\CT}
\newcommand{\Ik}{\mathcal I}

\newcommand{\C}{\mathbb C}
\newcommand{\dote}{\doteq}
\newcommand{\tD}{\widetilde\Delta}
\newcommand{\D}{\mathsf D}
\newcommand{\sprod}{\mathcal N}
\newcommand{\w}{\omega}
\newcommand{\dd}{\mathrm d}
\newcommand{\QQZ}{\Q/\Z}

\DeclareMathOperator{\diag}{diag}

\newcommand{\ringorder}[1]{%
\begin{tikzpicture}[baseline=(current bounding box.center),font=\small]
\draw[ink!55,line width=.65pt] (0,0) circle (.94);
\foreach \j in {0,...,4}{
\pgfmathsetmacro{\ang}{126-72*\j}
\ifnum\j=0\def\lab{c}\def\fc{ink}\def\tc{white}\else
\ifnum\j=#1\def\lab{-c}\def\fc{accent}\def\tc{white}\else
\def\lab{3}\def\fc{white}\def\tc{ink}\fi\fi
\node[circle,minimum size=6.8mm,inner sep=0pt,fill=\fc,text=\tc,draw=ink,line width=.45pt] at (\ang:.94) {$\lab$};}
\end{tikzpicture}}

\begin{document}
\maketitle
\begin{abstract}
\noindent
For every odd $c\ge5$ we classify the slice orderings of the pretzel parameters
$c,-c,3,3,3,-1,-1,-1,-1$. A knot in this family is topologically slice precisely when
$c$ and $-c$ are adjacent in the cyclic order of the five nonunit entries.
Every such knot is ribbon. For the separated orderings we fix oriented representatives
$K_c$. Their classes are nonzero and pairwise distinct even modulo doubles in the
topological concordance group. More precisely, in any sum divisible by two, each
prime power divides $(3c^2+1)/4$ for an even number of summands. The parameters
$c\equiv3,11\pmod {14}$ give independent classes in the same quotient.
For seventeen primes we separate the two residue classes contributing to
each prime-power count. This proves independence of the first $490$ classes,
from $c=5$ through $983$. The proof uses twisted Alexander polynomials of triple
covers and metabolizer cancellation along the graph of an anti-isometry.
The result at seven needs no computer search.
\end{abstract}

\section{Introduction}\label{sec:intro}
Consider the two pretzel knots
\[
 R_c=P(c,-c,3,3,3,-1,-1,-1,-1),\qquad
 K_c=P(c,3,-c,3,3,-1,-1,-1,-1).
\]
Moving one $3$ between $c$ and $-c$ leaves the Alexander polynomial unchanged.
It also leaves the order of the first homology of the triple branched cover unchanged.
Yet $R_c$ bounds a ribbon disk, while $K_c$ cannot even represent twice a class
in topological concordance. Throughout, $c$ is an odd integer at least five.

\begin{mainthm}[Orderings]\label{thm:A}
For any ordering of the displayed nine parameters the following are equivalent.
\begin{enumerate}
\item The entries $c,-c$ are consecutive in the cyclic order of the nonunit entries.
\item The resulting pretzel knot is ribbon.
\item It is smoothly slice.
\item It is topologically slice.
\end{enumerate}
\end{mainthm}
Topological sliceness means bounding a locally flat, properly embedded disk in
$B^4$. Only the five nonunit entries appear in Figure~\ref{fig:order}.
All nine boxes enter the calculation.

\begin{figure}[!ht]
\centering
\begin{tabular}{cc}
\ringorder{1}&\hspace{12mm}\ringorder{2}\hspace{12mm}\\[3pt]
\small Adjacent, $R_c$ & \small Separated, $K_c$
\end{tabular}
\caption{The nonunit entries in cyclic order. All four $-1$ boxes are present in both knots.}
\label{fig:order}
\end{figure}

\subsection{Concordance modulo doubles}
Let $\CT$ be the oriented, locally flat topological knot concordance group and
$V=\Vtop$. We give $K_c$ the diagram orientation specified in
Section~\ref{sec:fox}. Write $\kappa_c$ for its image in $V$, and put
\[
                 N_c=(3c^2+1)/4,\qquad
                 \Ik=\{c\ge5:c\equiv3,11\pmod {14}\}.
\]
Repetitions are allowed in the next two statements. Signs in a connected sum
are immaterial in $V$.

\begin{mainthm}[Prime powers]\label{thm:B}
If $\sum_{i=1}^n\kappa_{c_i}=0$ in $V$, then for every prime $q$ and integer
$e\ge1$,
\[
           \#\{i:q^e\mid N_{c_i}\}\equiv0\pmod2.
\]
In particular, the $\kappa_c$ are nonzero and pairwise distinct.
\end{mainthm}
Indeed $N_c>1$ increases strictly, so distinct parameters have different
prime-power divisors. For example, $N_{17}=7\cdot31$ and $N_{45}=7^2\cdot31$.
The coordinate at $49$ distinguishes these two knots even though their sets
of prime divisors agree.

\begin{mainthm}[Individual parameters at seven]\label{thm:C}
In any relation $\sum_i\kappa_{c_i}=0$ in $V$, each $c\in\Ik$ occurs an even
number of times. In particular $\{\kappa_c:c\in\Ik\}$ is linearly independent
over $\F_2$, even after quotienting $V$ by the span of the other parameters.
\end{mainthm}

The quotient in these statements allows doubles of \emph{arbitrary} knots.
For example, Theorem~\ref{thm:C} rules out a slice sum
$K_{11}\# K_{17}\# X\# X$ for every oriented knot $X$.
It gives no assertion about the orders of the classes in $\CT$.
All the orderings in Theorem~\ref{thm:A} are algebraically slice
(Proposition~\ref{prop:ordinary}).

\begin{cor}\label{cor:big}
The classes $\kappa_c$ with $c\in\Ik$ or with some prime power $q^e>c$
dividing $N_c$ are linearly independent in $V$.
\end{cor}
\begin{proof}
Discard even multiplicities and apply Theorem~\ref{thm:C}. If an index remains,
take the largest $c$ and a witnessing $q^e$. For another index $d<c$ with
$q^e\mid N_d$ we would have $q^e\mid(c-d)(c+d)$. Here $q$ is odd, $q\ne3$
and $q\nmid c$. Thus $q^e$ divides one factor. But $0<c-d<q^e$ and
$0<c+d<2q^e$ with $c+d$ even. Both are impossible. This contradicts
Theorem~\ref{thm:B}.
\end{proof}

The prime-power counts forget which root of $3c^2+1=0\bmod q$ occurs.
For seventeen primes, Proposition~\ref{prop:residue} recovers that information.
For example, the five terms indexed by $5,7,79,141,223$ pass all the tests
in Theorems~\ref{thm:B} and~\ref{thm:C} together, yet their sum is nonzero
in $V$. Splitting the count at $13$ detects it. Corollary~\ref{cor:finite}
gives independence for all odd $c$ from $5$ through $983$ simultaneously.

\subsection{Earlier work and the argument}
Lecuona's adjacent-pair move \cite[Proposition~2.1]{Le} and the ribbon disk for
$10_{75}$ in Lecuona--Wand \cite[Proposition~4.1]{LW} give the positive direction.
The unit entries place this family outside the hypotheses of \cite[Conjecture~2.4]{Le}.
Herald, Kirk and Livingston \cite[\S11]{HKL} used triple covers to distinguish
mutant pretzels, including the nonslice ordering $P(3,5,-3,-5,7)$.
Miller \cite[Theorem~1.4]{Mi} treated a family of four-stranded mutants.
The density results of \cite[Theorems~A--C]{Ge} concern at least two opposite
pairs of distinct magnitudes greater than one, together with one extra parameter.
Here there is just one opposite pair, the three $3$'s repeat, and all admissible
values of $c$ are treated.

Kirk and Livingston proved the twisted norm obstruction \cite{KL} and
the cancellation theorem for metabolizers \cite[Theorem~3.7]{KM}.
Their work also uses supports of eigencharacters and linear codes
\cite[\S5]{KM}. Here a putative double introduces two copies of an arbitrary
knot. We use the graph of an anti-isometry in the cancellation theorem.
The choice of graph lets us extend each eigencharacter so that its two
new restrictions agree up to a single sign. Counting irreducible factors
fixed by two involutions then removes the unknown knot. A scaled linking
pairing accounts for the varying prime exponents in~\eqref{eq:order}.

Sections~\ref{sec:fox}--\ref{sec:char} give the diagram and norm test.
Section~\ref{sec:seven} treats seven and Section~\ref{sec:ordinaryq} treats
the other primes. Sections~\ref{sec:ambient}--\ref{sec:finish} prove the
theorems. For Theorem~\ref{thm:C} one may go from the end of
Section~\ref{sec:seven} to the definition of $\nu_d$ in
Section~\ref{sec:ambient}, then use Lemma~\ref{lem:graph} and the proof of
Theorem~\ref{thm:C}. Section~\ref{sec:residues} separates the residue classes.

\section{The diagram and the ordinary polynomial}\label{sec:fox}

Unit entries can be moved by flypes, and cyclic permutation and reversal
preserve the unoriented knot type \cite[\S2]{LW}. Up to these operations there
are two arrangements, since the shorter interval from $c$ to $-c$ contains
zero or one of the three $3$'s. We use reversal here only for sliceness.
For fixed $c$ there are $9!/(3!\,4!)=2520$ ordered parameter lists.
After the five nonunit slots and the slot for $c$ are fixed, two of the
four choices for $-c$ give adjacency. Hence each arrangement accounts for
$1260$ lists. This counts lists before identifying isotopic knots.

A saddle at the adjacent opposite pair of $R_c$ gives a split unknot and
\[
                 J=P(3,3,3,-1,-1,-1,-1)
\]
by the local move in \cite[Figure~1]{Le}. Up to mirror image $J$ is $10_{75}$
and is ribbon \cite[Proposition~4.1 and Figure~2]{LW}. Start with a ribbon disk
for $J$, create a split circle and attach the reverse fusion band. This constructs
a ribbon disk for $R_c$. Figure~\ref{fig:band} shows the band before the
cancellations. The two exposed crossings cancel by a Reidemeister~II
move across the upper edge of the band. Sliding the lower edge past
successive pairs of opposite crossings leaves the split circle.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.06cm,y=1cm,line width=.83pt,draw=ink,
  line cap=round,line join=round,font=\small]
\foreach \offset in {0,7.2}{
 \begin{scope}[xshift=\offset cm]
  \draw (0,3.05) -- (.52,3.05) .. controls (.78,3.05) and (.8,3.03) .. (.8,2.73);
  \draw (4.8,3.05) -- (4.28,3.05) .. controls (4.02,3.05) and (4,3.03) .. (4,2.73);
  \draw (1.8,2.73) .. controls (1.8,3.13) and (3,3.13) .. (3,2.73);
  \draw (1.8,2.73) .. controls (1.8,2.30) and (.8,2.39) .. (.8,1.98);
  \draw (3,2.73) .. controls (3,2.30) and (4,2.39) .. (4,1.98);
  \fill[white] (1.3,2.35) circle (2.55pt) (3.5,2.35) circle (2.55pt);
  \draw (.8,2.73) .. controls (.8,2.30) and (1.8,2.39) .. (1.8,1.98);
  \draw (4,2.73) .. controls (4,2.30) and (3,2.39) .. (3,1.98);
  \draw (.8,1.98)--(.8,1.25) (4,1.98)--(4,1.25);
  \draw (1.8,1.98)--(1.8,1.8) (3,1.98)--(3,1.8)
        (1.8,1.46)--(1.8,1.25) (3,1.46)--(3,1.25);
  \draw (.8,.55) .. controls (.8,.23) and (.78,.22) .. (.52,.22) -- (0,.22);
  \draw (4,.55) .. controls (4,.23) and (4.02,.22) .. (4.28,.22) -- (4.8,.22);
  \draw (1.8,.55) .. controls (1.8,.15) and (3,.15) .. (3,.55);
  \foreach \xx/\num in {1.3/{c-1},3.5/{1-c}}{
    \draw[fill=ink!4,line width=.55pt] (\xx-.69,.55) rectangle (\xx+.69,1.25);
    \node at (\xx,.9) {$\num$};
  }
  \fill[accent!13] (1.8,1.46) rectangle (3,1.80);
  \draw[accent,densely dashed,line width=.52pt] (1.8,1.46) rectangle (3,1.80);
 \end{scope}
}
\draw[accent,line width=1.75pt] (1.8,1.46)--(1.8,1.8) (3,1.46)--(3,1.8);
\begin{scope}[xshift=7.2cm]
 \draw[accent,line width=1.75pt] (1.8,1.46)--(3,1.46) (1.8,1.8)--(3,1.8);
 \node at (2.4,-.19) {After the saddle};
\end{scope}
\node at (2.4,-.19) {Adjacent boxes of $R_c$};
\draw[-{Stealth},ink,line width=.62pt] (4.82,1.94)--(6.76,1.94)
   node[midway,above] {saddle};
\draw[-{Stealth},accent,line width=.62pt] (6.76,1.35)--(4.82,1.35)
   node[midway,below] {fusion};
\end{tikzpicture}
\caption{The band between the first and second crossings of each box.
Solid blue edges are the attaching arcs in each direction. The lower boxes
give the remaining signed half twists. The other seven boxes are unchanged.}
\label{fig:band}
\end{figure}

\subsection{A deficiency-one presentation}
Number the top bridges $0,\ldots,n-1$ cyclically for an odd number $n$ of odd
boxes. Orient the top and bottom connectors to the right. Thus the left strand
enters the top of each box downwards and the right strand leaves upwards.
Let $x_i$ be the positive meridian on the top bridge immediately to the left
of box $i$. Read both strands downwards for the braid calculation, starting
with $(x_i,x_{i+1}^{-1})$. Take a positive half twist to act by
$(A,B)\mapsto(ABA^{-1},A)$. This fixes $AB$ and its square conjugates both
entries by $AB$. Consequently for $p_i=2h_i+1$ the right output is
\[
  R_i=D_i^{h_i}x_iD_i^{-h_i},\qquad D_i=x_i x_{i+1}^{-1}.
\]
This also holds for negative twists by inversion. The left output is
$R_{i-1}^{-1}$, so $R_{i-1}^{-1}R_i=D_i$. Eliminating the interior Wirtinger
generators and adjoining the common word $w$ gives
\begin{equation}\label{eq:group}
 \pi=\langle x_0,\ldots,x_{n-1},w\mid R_i x_{i+1}=w,\quad 0\le i<n\rangle .
\end{equation}
The relation across the last connector is included. Here $w$ has abelianization
two, while the $x_i$ have abelianization one.

\begin{prop}\label{prop:ordinary}
All orderings are algebraically slice. With $h=(p-1)/2$ write
$f_p(s)=1+h(1-s)$, $g_p(s)=s-h(1-s)$, and set $b(s)=s^3-4s^2+3s-1$.
Up to a Laurent unit the Alexander polynomial and the triple-cover order are
\begin{align}
 \Delta_c(s)&\dote f_c(s)g_c(s)\,B(s),&
 B(s)&=\frac{(2-s)^3s^4+(2s-1)^3}{1+s}=s^3 b(s)b(s^{-1}),\label{eq:ordinary}\\
 |H_1(\Sigma_3(K_c);\Z)|&=(37N_c)^2.&&\label{eq:order}
\end{align}
\end{prop}
\begin{proof}
Abelianized Fox differentiation of $R_i x_{i+1}$ gives
$f_{p_i}(s)\dd x_i+g_{p_i}(s)\dd x_{i+1}$. The cyclic coefficient matrix $C$
has row sum $1+s$. Replacing a meridian column by the common column of
$-1$'s gives determinant $\pm\det C/(1+s)$ by column addition. This minor
is the Alexander polynomial since the deleted generator is a meridian.
For odd $n$, $\det C=\prod_i f_{p_i}+\prod_i g_{p_i}$.
Now $f_{-p}=g_p$ and $g_p(s)=s f_p(s^{-1})$, proving~\eqref{eq:ordinary}.

For completeness, in the infinite cyclic cover the kernel of the first boundary
map is free on the coordinates other than the deleted meridian. Indeed its
entry $s-1$ divides every entry and is a non-zero-divisor. Thus the minor is
a square presentation of the Alexander module $\mathcal A=\pi'/\pi''$.
Writing $T$ for meridian conjugation, one has
$H_1(\Sigma_3;\Z)=\mathcal A/(T^3-1)\mathcal A$ by abelianizing the index-three
subgroup after killing the cube of the meridian. On restricting the presentation
modulo $s^3-1$, its integral determinant is the product of the three evaluations
at cube roots of unity, by diagonalizing cyclic shift over $\C$.
For a primitive cube root $\w$, $B(\w)=37$ and
$f_c(\w)g_c(\w)=\w N_c$. Since $\Delta_c(1)=\pm1$, this proves~\eqref{eq:order}.

The two disks joined by the nine twisted bands form an orientable Seifert
surface of genus four, since all twists are odd. Its Seifert matrix $A$ is
nonsingular over $\Q$ by the breadth eight in~\eqref{eq:ordinary}.
The isometry $A^{-1}A^{\mathsf T}$ preserves $A$ and its characteristic
polynomial is proportional to $\Delta_c$. The two linear factors are distinct
reciprocals. The cubic $b$ has no rational root, and its reciprocal is a
different irreducible cubic. All eight eigenvalues are therefore distinct.

Let $D$ be the sum of the rational primary subspaces for $f_c$ and $b$.
It has dimension four. For two eigenvectors in $D\otimes\C$ with eigenvalues
$\xi,\eta$, invariance gives $A(v,w)=\xi\eta\, A(v,w)$. No two roots chosen
above multiply to one. Thus $A$ vanishes on $D$. The lattice $D\cap\Z^8$
has rank four and is saturated, since any integral vector with a nonzero
multiple in $D$ already belongs to $D$. It is a direct summand and gives the
required metabolizer for the Seifert form.
\end{proof}

\section{Characters and meridian minors}\label{sec:char}

For a knot $L$ write $H(L)=H_1(\Sigma_3(L);\Z)$. This group is finite because
$\Delta_L(1)=\pm1$ prevents $1+s+s^2$ from dividing $\Delta_L$.
Use the deck action $T$ induced by conjugation by a positive meridian $\mu$.
There is no nonzero invariant character $H(L)\to\F_q$. Such a character
would extend across $\pi'\rtimes\langle\mu\rangle$ by sending $\mu$ to zero,
contradicting meridional generation of the abelianization. In particular $T-1$
is invertible on each primary group, since a nontrivial cokernel would have a
prime-order quotient.

\subsection{The norm condition}
Take $q$ an odd prime different from three, $d=q^a$ with $a\ge1$, and put
$E_d=\Q(\zeta_d)$ for $\zeta_d=\exp(2\pi i/d)$. In $E_d[t^{\pm1}]$ the involution
$*$ conjugates coefficients and sends $t$ to $t^{-1}$. A norm means a nonzero
element of the form $ff^*$ up to a unit. We use $\dote$ for equality up to
a nonzero constant times a power of the variable.

\begin{thm}[Kirk--Livingston]\label{thm:KL}
If $L$ is topologically slice there is a $T$-invariant metabolizer
$M=M^\perp$ of the linking pairing on $H(L)$ such that for every character
$\chi:H(L)\to\Z/d$ vanishing on $M$, the reduced twisted Alexander
polynomial $\tD_{L,\chi}$ of the triple cyclic cover of the exterior is a norm
over $E_d$.
\end{thm}
This is \cite[Theorem~6.2]{KL} in the formulation of
\cite[Theorem~2.3]{Mi}, with covering degree three. In particular $d$ can
be fixed in advance and the same $M$ works for all these characters.
We need characters with values in $\Z/d$ whose images may be smaller.
The character is pulled back from the branched cover. The variable $t$ records
one turn in the cover, so $\mu^3$ has weight $t$. Reduction divides the order
of twisted $H_1$ by $t-1$ for a nonzero character, with no division for zero.

\subsection{A matrix convention}
We use eigencharacters $\chi(Tv)=\lambda\chi(v)$ with
$1+\lambda+\lambda^2=0$ in $\Z/d$. Set
\[
 \D(a)=\diag(\zeta_d^a,\zeta_d^{\lambda a},\zeta_d^{\lambda^2 a}),\qquad
 S=\begin{pmatrix}0&1&0\\0&0&1\\t&0&0\end{pmatrix}.
\]
For $h\in\pi'$ send $h\mu^j$ to $\D(\chi([h]))S^j$.
This is a representation since $S\D(a)S^{-1}=\D(\lambda a)$.
It is the induced right module for the cover character. Indeed, on the
three cosets with representatives $1,\mu,\mu^2$, right multiplication by
$h$ acts through the three conjugates of $h$, and $\mu$ permutes the
basis with the last transition weighted by $t$. Shapiro's lemma identifies
the homology, as in \cite[\S7]{HKL}. This description applies unchanged
to prime powers.

\begin{lem}[Deleted minor]\label{lem:minor}
Use a deficiency-one Wirtinger presentation or~\eqref{eq:group}, with a
positive meridian column deleted after taking the Fox matrix. Write $F$ for
the resulting square block matrix evaluated in this representation. Then
\[
 \det F \dote
 \begin{cases}
  (t-1)^2\tD_{L,\chi}(t), &\chi\ne0,\\
  \sprod\Delta_L(t):=\displaystyle\prod_{s^3=t}\Delta_L(s),&\chi=0 .
 \end{cases}
\]
The determinant is nonzero. In a connected sum, meridian minors multiply
up to units when the characters are restrictions of a single eigencharacter.
\end{lem}
\begin{proof}
The zero-character formula follows by diagonalizing $S$ over a splitting
field, then taking three ordinary meridian minors. The general determinant
reduces to this one modulo $1-\zeta_d$ since the matrix entries are in
$\Z[\zeta_d][t^{\pm1}]$ and $\Z[\zeta_d]/(1-\zeta_d)=\F_q$. The same diagonalization works over an extension of $\F_q(t)$.
The reduction is nonzero since $\Delta_L(1)=\pm1$.

For $\chi\ne0$ an element of $\pi'$ acts by a diagonal matrix with no
eigenvalue one, so twisted $H_0$ vanishes. Use row vectors for the right module,
with relations indexing block rows. Write $C_1=U\oplus B_0$ where $B_0$ is the
deleted block and $D=\partial_1|_{B_0}$. Then $\det D=t-1$, up to sign, as
$\det\D(a)=1$. Projection to $U$ embeds $\ker\partial_1$ because $D$ is
injective. Its image is the kernel of $U\to\operatorname{coker}D$ induced by
$\partial_1$, and this map is onto. Dividing out by the projected relations
gives
\[
  0\longrightarrow H_1\longrightarrow\operatorname{coker}F
      \longrightarrow\operatorname{coker}D\longrightarrow0 .
\]
The presentation complex suffices in degrees zero and one because its
universal cover is simply connected. Orders over the Laurent PID give one
division by $t-1$, and reduction gives the second.

The cover of a connected sum splits along spheres into the corresponding
branched covers, inducing a $T$-equivariant orthogonal sum on homology.
For the exterior groups identify a positive meridian in each presentation.
With this generator as $\mu$ all representations agree on it. After deletion
the Fox matrix is block diagonal. Conjugating each summand representation
to this convention changes its determinant by at most a unit.
\end{proof}

In particular, for a nonzero global character with $a_0$ nonzero restrictions,
the reduced polynomial is, up to a unit,
\begin{equation}\label{eq:sum}
 (t-1)^{2a_0-2}\!
 \prod_{\chi_i\ne0}\tD_{L_i,\chi_i}(t)
 \prod_{\chi_i=0}\sprod\Delta_{L_i}(t).
\end{equation}
For example, for $L_1\# L_2$ with $\chi_1\ne0$ and $\chi_2=0$, we have
$a_0=1$ and
\[
  \tD_{L_1\#L_2,\chi}(t)\dote
  \tD_{L_1,\chi_1}(t)\prod_{s^3=t}\Delta_{L_2}(s).
\]
The second factor remains, and no extra power of $t-1$ occurs.
The product $\sprod$ commutes with $*$, so the zero-character factors for
the $K_c$ are norms. Also $(t-1)^2$ is a norm up to a unit.

\subsection{Coordinates on a pretzel diagram}
For the single-knot calculation let $d=q\mid N_c$. Then $N_c$ is odd and
prime to three. Since $(3c)^2=-3\bmod q$, we have $q\equiv1\bmod3$.
The action splits over $\F_q$ with primitive cube eigenvalues.
Write $\rho(x_i)=\D(a_i)S$. Adding a common $u$ to all $a_i$ amounts to
conjugation by $\D(u/(1-\lambda))$. It changes the exponent of $\rho(w)$ by
$(1+\lambda)u$, so we may normalize $\rho(w)=S^2$ uniquely.
Conversely, a solution of the relations gives an eigencharacter by taking the
first exponent on $\pi'$. Two choices with the same restriction have the same
differences $a_i-a_j$, hence agree after normalization.

For brevity evaluate $f_p,g_p$ at $\lambda$. The normalized equations are
\begin{equation}\label{eq:color}
  f_{p_i}a_i+g_{p_i}a_{i+1}=0,\qquad
  f_pg_p=\lambda(3p^2+1)/4.
\end{equation}
Indeed the exponent of $\rho(R_i)$ is $a_i+h_i(1-\lambda)(a_i-a_{i+1})$.
Write $D_i$ also for its earlier group word evaluated as $\D(a_i-a_{i+1})$,
and put $B_i=\rho(R_i)=\D(-\lambda a_{i+1})S$.
Let $L_h(z)=(1-z^h)/(1-z)$ as a Laurent polynomial, so $L_h(1)=h$.
With $U_i=\dd x_i$, $V_0=\dd w$, the block row of the relation is
\begin{equation}\label{eq:fox}
 D_i^{h_i}U_i+B_iU_{i+1}-V_0+
 (I-B_i)L_{h_i}(D_i)(U_i-D_iU_{i+1}).
\end{equation}
This follows by differentiating $D_i^{h_i}x_iD_i^{-h_i}x_{i+1}w^{-1}$
using $\dd(uv)=\dd u+\rho(u)\dd v$. For $n=9$ we delete $U_8$.
Subtracting the last block row from the others eliminates $V_0$. In each of
the remaining eight blocks of three rows, only the last row can contain $t$,
linearly. Thus $\deg_t\det F\le8$.

\section{The calculation at seven}\label{sec:seven}

Here $7\mid N_c$ is equivalent to $c\in\Ik$. Choose $x$ from $\{c,-c\}$
so that $x\equiv3\bmod7$, and write $k=(x-1)/2$. After cycling and moving
the unit boxes by flypes the parameters become
\[
 (x,\underbrace{3,\ldots,3}_{r},-x,\underbrace{3,\ldots,3}_{3-r},-1,-1,-1,-1),
 \qquad r=\begin{cases}1&x=c,\\2&x=-c.\end{cases}
\]
Put $j=r+1$. A change of orientation would exchange the eigenvalues and
invert $t$. Both lines below give the same reciprocal polynomial.

\begin{prop}\label{prop:seven}
Each of the two eigenspaces of $\Hom(H(K_c),\F_7)$ is one-dimensional.
For every nonzero eigencharacter its reduced polynomial is associated to
\begin{align}
 P_k(t)&=\prod_{s^3=t} F_k(s),\label{eq:Pk}\\
 F_k(s)&=\frac{(k+1-ks)(2-s)^2s^4+((k+1)s-k)(2s-1)^2}{1+s}.\notag
\end{align}
Each $P_k$ has a unit-circle root of odd multiplicity, and different allowed
$k$ give relatively prime polynomials.
\end{prop}

\begin{proof}
For $\lambda=2$, a box congruent to $3$ forces $a_{i+1}=0$, one congruent to
$-3$ forces $a_i=0$. For $\lambda=4$ the two rules interchange. The unit boxes
give $a_{i+1}=-\lambda a_i$. Hence the two lines are spanned by $e_{j+1}$
and $e_j$, respectively. Take the nonzero entry to be one. Other nonzero
values act by Galois conjugation.

At the $-x$ box the diagonal $D_i$ has order seven and $I-D_i$ is invertible.
Thus both $D_i^{h_i}$ and $L_{h_i}(D_i)$ depend only on $h_i\bmod7$. In the
\emph{evaluated row} we can replace $-x$ by $-3$. The boxes on either side
of the nonzero bridge now have parameters $p,-p$ with $p=\pm3$.
For consecutive meridians $u,v,w'$ with images $S,\D(1)S,S$, write
\[
 W_h(u,v)=(uv^{-1})^hu(uv^{-1})^{-h}v=W_{-h-1}(v,u).
\]
The equality follows by setting $P=uv^{-1}$ and writing both sides as
$P^{h+1}vP^{-h}v$. Thus the two rows have the form
\[
 A\dd u+B'\dd v-V_0,\qquad B'\dd v+A\dd w'-V_0 .
\]
Here $D=\D(-1)$, $R=D^h S D^{-h}$, $L_i=L_i(D)$ and
\[
 A=L_{h+1}-R L_h,\qquad B'=R L_{h+1}-D L_h.
\]
For diagonal $U,V'$ we have $\det(U+RV')=\det U+t\det V'$.
Also $\det D=1$ and $\det(I+D)=2+\sum_{i=1}^6\zeta_7^i=1$.
Substituting $L_1=I$, $L_2=I+D$, $L_{-1}=-D^{-1}$ and
$L_{-2}=-D^{-1}-D^{-2}$ gives
\[
 (\det A,\det B')=
 \begin{cases}(1-t,t-1)&h=1,\\ (t-1,1-t)&h=-2.\end{cases}
\]
Subtract the two rows and use $\dd u-\dd w'$ as one variable.
Expand along the difference row, then the sole remaining $\dd v$ column
block. The deleted bridge $8$ is outside this pair. The factor is
$\pm(t-1)^2$, and identifying $\dd u=\dd w'$ leaves the all-zero coloring
of $P(x,3,3,-1,-1,-1,-1)$. The scalar cyclic determinant in
Proposition~\ref{prop:ordinary} gives $F_k$. Lemma~\ref{lem:minor} now
gives~\eqref{eq:Pk}.

Put $v=s+s^{-1}$. Direct expansion gives the simpler expression
\begin{equation}\label{eq:trace}
 s^{-3}F_k(s)=G_k(v)=-k(v-2)(v-3)(v-1)+v^2-5v+7 .
\end{equation}
We have $k\equiv1\bmod7$ and $k\ne1$, so $k\ge8$ or $k\le-6$.
Now $G_k(2)=1$, whereas $G_k(3/2)=(14-3k)/8<0$ in the first case and
$G_k(0)=6k+7<0$ in the second. An odd-multiplicity root in $(-2,2)$ lifts
to odd-multiplicity unit roots of $F_k$, since $s\mapsto s+s^{-1}$ is
unramified there.

We check that cubing neither merges these roots nor makes two parameters
share one. At a common nonzero root of $F_k,F_l$ for $k\ne l$,
\eqref{eq:trace} would give $v\in\{1,2,3\}$, where $v^2-5v+7$ never vanishes.
For any $k,l$, including $k=l$, consider $F_k(s)$ and $F_l(\w s)$.
Reduce their resultant by $\Z[\w]\to\F_7$, $\w\mapsto2$. The reductions are
$f(s)$ and $f(2s)$ with
\[
            f(s)=-s^6+2s^4-s^3+2s^2-1 .
\]
Their difference is $s^2(1+5s^2)$ in $\F_7[s]$. Neither $0$ nor $\pm2$
is a zero of $f$, so the resultant is nonzero. The case $\w^2$ follows by
interchanging the polynomials and changing variables. All leading and
constant coefficients are nonzero. As $s\mapsto s^3$ is unramified off
zero, the asserted multiplicities and coprimality follow.
\end{proof}

\begin{lem}[Factors at seven]\label{lem:sevenfixed}
For every $a\ge1$ all monic irreducible factors of $P_k$ over $E_{7^a}$
are fixed by coefficient conjugation. Some such factor occurs with odd
multiplicity and is also fixed, up to a unit, by $*$.
\end{lem}
\begin{proof}
The leading and constant coefficients in~\eqref{eq:Pk} are $-k^3$.
Substituting $k\equiv1\bmod 7$ gives
\[
 P_k(t)\equiv -(t^3-3t^2+t-1)(t^3-t^2+3t-1)\pmod 7.
\]
The two cubics are distinct and neither has a root among the seven residues.
In the local ring at $1-\zeta_{7^a}$ the leading coefficient is a unit.
After normalization the polynomial is monic over this discrete valuation
ring, so all monic factors over its fraction field have coefficients in it. Conjugation acts trivially on the residue
field. A conjugate pair of distinct factors would give a repeated factor
after reduction, contradicting the displayed product.

Take an odd-multiplicity unit root from Proposition~\ref{prop:seven}.
The minimal polynomial of this root has odd multiplicity by separability.
It shares the root with its $*$-transform, since $z=1/\bar z$ on the unit
circle. Irreducibility proves the last assertion.
\end{proof}

\section{Two Laurent polynomials for the remaining primes}\label{sec:ordinaryq}
\begin{prop}\label{prop:away}
Let $q\ne7$ divide $N_c$. Both primitive eigenvalues occur with multiplicity
one on $\Hom(H(K_c),\F_q)$. For every nonzero eigencharacter, $\tD_{K_c,\chi}$
is associated to a real reciprocal sextic which is not a norm over $E_q$.
\end{prop}

\subsection{Eliminating the twisting parameter}
Now $q\ge13$. Set $f=2-\lambda$, $g=2\lambda-1$. Since $fg=7\lambda\ne0$,
only the two variable boxes have a vanishing coefficient in~\eqref{eq:color}.
The coefficients interchange on replacing $c$ by $-c$ and
$f_c(\lambda^2)=g_c(\lambda)/\lambda$. Each of the following cases therefore
occurs once. Write $a_i=(1-\lambda)u_i$.
\begin{equation}\label{eq:lines}
\begin{array}{ccl}
 \mathrm A & g_c=0 & u=(0,-g,f,0,0,0,0,0,0),\\
 \mathrm B & f_c=0 & u=(\lambda f^2,0,0,g^2,-gf,f^2,-\lambda f^2,
                                  \lambda^2 f^2,-f^2).
\end{array}
\end{equation}
Indeed, in A the equations force $a_0=a_3=0$, and in B they force
$a_1=a_2=0$. Propagation on the remaining nonsingular paths gives the
displayed vectors and one free scalar. Nonzero scalars act by Galois
automorphisms, which preserve the norm condition.

Lift $u_i$ to $\Z[\w]$ by replacing $\lambda$ by $\w$ in~\eqref{eq:lines}
and lift $a_i$ accordingly. Represent an exponent $i+j\w$ by $X^iY^j$.
In $\D$ the other two exponents are obtained by multiplication by $\w,\w^2$.
Setting $X=\zeta_q$, $Y=\zeta_q^\lambda$ specializes these expressions to the
given representation. Equation~\eqref{eq:color} gives, in $\F_q$,
\[
                h_i(a_i-a_{i+1})=-u_i-\lambda u_{i+1}.
\]
Hence we use $-u_i-\w u_{i+1}$ for the exponent in $D_i^{h_i}$.
For $i=0,2$ the difference $a_i-a_{i+1}$ is nonzero, so $I-D_i$ is
invertible after specialization. Insert a three-component variable $Z_i$
and, just before the corresponding row~\eqref{eq:fox}, the equation
\[
 (I-D_i)Z_i-U_i+D_iU_{i+1}=0.
\]
Replace $L_{h_i}(D_i)(U_i-D_iU_{i+1})$ in that row by
$(I-D_i^{h_i})Z_i$. In the other boxes use $L_1=I$ and $L_{-1}=-D_i^{-1}$.
With columns $U_0,\ldots,U_7,V_0,Z_0,Z_2$ this defines a $33$ by $33$
Laurent matrix $E$. Elimination gives, at the given roots of unity,
\begin{equation}\label{eq:cleared}
       \det E=\pm\det F\det(I-D_0)\det(I-D_2).
\end{equation}
The extra factors are nonzero constants in $t$. Their behavior at the
prime above $q$ will matter later.

\subsection{A finite Fourier sum}
For each of A and B, exact expansion gives
\begin{equation}\label{eq:table}
 \mathcal P=\frac{\det E}{(t-1)^2}
   =\sum_{i,j}X^iY^j\sum_{l=0}^6 h_{ijl}t^l,\qquad
 h_{ijl}=h_{ij,6-l}=h_{-i,-j,l}\in\Z .
\end{equation}
Thus specialization on the two unit circles gives a real reciprocal
polynomial. Its constant term and degree after cyclotomic specialization
are also confirmed by Lemma~\ref{lem:reduction} below, whose reduction
calculation is independent of the non-norm assertion.

If a nonzero specialization on these circles is a norm, symmetry centers it at degree three,
even if the outer coefficients vanish. Thus $\mathcal P=b t^3 F_0 F_0^*$
for some $b$ which is real by evaluation on the circle away from zeros.
In particular $\mathcal P(1)\mathcal P(-1)\le0$.
Put $n(i,j)=i^2-ij+j^2$. Define weights by
\[
 W_{\rm A}=2+X+Y+2XY,\qquad
 W_{\rm B}=\sum_{i,j} b_{n(i,j)} X^iY^j,\quad
 \begin{array}{c|rrrrrr}
 n&16&28&31&49&52&64\\\hline
 b_n&3&3&-3&4&-5&-6
 \end{array}
\]
with all other $b_n=0$. Define $V_W=\mathcal P(1)\mathcal P(-1)
W(X,Y)W(X^{-1},Y^{-1})$. The arguments $\pm1$ here specify $t$ alone.
The exact integer convolutions give Table~\ref{tab:weights}.
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}crrrrr@{}}
\toprule
Case & Terms in $W$ & Terms in $V_W$ & Max.\ $n$ in $V_W$ &
 $[X^0Y^0]V_W$ & $V_W(1,1)$\\
\midrule
A &4&791&243&$2\,131\,740$&0\\
B &66&$12\,673$&$3\,600$&$19\,977\,402$&0\\
\bottomrule
\end{tabular}
\caption{Integer data for the large-prime test. Appendix~\ref{app:checks}
gives the expansion and independent checks.}\label{tab:weights}
\end{table}

If $i+\lambda j=0\bmod q$, then $q\mid n(i,j)$ since
$n(i,j)\equiv(i+\lambda j)(i+\lambda^2j)\bmod q$. For $q$ larger than the
indicated maximum, the only surviving frequency is therefore $(0,0)$.
Orthogonality gives
\[
 \frac1q\sum_{m=0}^{q-1} V_W(\zeta_q^m,\zeta_q^{\lambda m})
                       =[X^0Y^0]V_W>0 .
\]
The $m=0$ term vanishes. All weights on the circle are squared absolute
values. Some nonzero $m$ violates the norm inequality, and Galois conjugation
excludes a norm for every nonzero multiple of the character.

\subsection{Small primes and a check for later use}
Take both primitive cube roots $\lambda$ for each prime $q\equiv1\bmod3$
from $13$ to the appropriate bound, inclusive. Specialize $X=z$, $Y=z^\lambda$
in $\F_r$, with $r$ prime and $z$ of order $q$. If the resulting polynomial
$H$ has nonzero outer coefficients, a norm over $E_q$ would give a product
of two cubics over $\F_r$ by \cite[Lemma~8.6]{HKL}. Indeed one can localize
the cyclotomic integers at the reduction prime and apply Gauss's lemma to
primitive factors. The endpoint condition preserves their degrees.
No compatibility of the finite field map with complex conjugation is required.

Each certificate verifies squarefreeness and gives
$d_j=\deg\gcd(H,t^{r^j}-t)$ for $1\le j\le3$. The conditions are
\[
 d_3=d_1,\qquad d_1=0\quad\text{or}\quad (d_1\le2\ \text{and}\ d_2=d_1).
\]
The first excludes an irreducible cubic. The others exclude a linear factor
together with a quadratic, and three linear factors. The complete counts are
as follows, with columns indexed by degrees of irreducible factors.
\begin{center}
\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Case & Primes & Certificates & $6$ & $4+2$ & $4+1+1$ & $2+2+2$\\
\midrule
A&24&48&14&4&14&16\\
B&246&492&142&114&126&110\\
\bottomrule
\end{tabular}
\end{center}
For instance $c=5$ gives $q=19$. At $r=191$ use $(\lambda,z)=(7,177)$
in A and $(11,69)$ in B. The coefficients through degree three are $(144,42,133,37)$ and $(184,138,178,100)$, with the rest
determined by reciprocity. Both sextics are irreducible. Together with
the Fourier sum and the degree calculation below this proves
Proposition~\ref{prop:away}.\hfill$\square$

The next argument needs eight additional tests at $31$ and $37$.
A factorization of type $4+2$ rules out a cubic divisor but leaves the
sextic reducible. For Lemma~\ref{lem:reduction} we need irreducibility
itself in these exceptional cases. For either listed
$\lambda$ the prescribed $r,z$ give the indicated coefficients and
$d_1=d_2=d_3=0$. This proves irreducibility in the residue field and hence
over $E_q$.
\begin{center}
\small
\begin{tabular}{@{}cccrrl@{}}
\toprule
Case & $q$ & $\lambda$ & $r$ & $z$ & $[H_0,H_1,H_2,H_3]$\\
\midrule
A&31&5,25&1489&296&$[34,897,1108,91]$\\
B&31&5,25&311&47&$[287,100,160,255]$\\
A&37&10,26&149&16&$[17,113,16,58]$\\
B&37&10,26&149&114&$[89,72,24,6]$\\
\bottomrule
\end{tabular}
\end{center}

\section{Factors that survive an arbitrary double}\label{sec:ambient}
For a monic polynomial $p$ with $p(0)\ne0$, let $\bar p$ denote coefficient
conjugation, and $p^\dagger$ the monic associate of $p^*$.
We count factors fixed by \emph{both} operations. The second condition
controls norms. The first controls the change of character $\chi\mapsto-\chi$.

\begin{lem}\label{lem:reduction}
Let $q\mid N_c$ and let $\chi$ be a nonzero eigencharacter of order $q$.
The meridian determinant divided by $(t-1)^2$ has degree six and nonzero
constant term. Every monic irreducible factor over $E_q$ is fixed by
coefficient conjugation and stays irreducible over $E_{q^a}$ for every $a\ge1$.
\end{lem}
\begin{proof}
\emph{Reduction of the minor.}
Work with the original $27$ by $27$ matrix $F$. The factors clearing
denominators in~\eqref{eq:cleared} would vanish on reduction.
The polynomial $D_\chi=\det F/(t-1)^2$ has integral cyclotomic coefficients
by monic division, using Lemma~\ref{lem:minor} and the degree bound after
\eqref{eq:fox}. Modulo $1-\zeta_q$ the determinant becomes the zero-character
minor. With the actual presentation~\eqref{eq:group} the scalar minor is
exactly $\pm f_cg_c B$, with no monomial shift, by the column calculation
above. Since $q\mid N_c$, $f_cg_c\equiv(s^2+s+1)/3$. Thus
\begin{equation}\label{eq:modq}
 D_\chi\equiv\pm D_*(t)/27,\qquad
 D_*=\sprod B=-(t^3-31t^2-6t-1)(t^3+6t^2+31t-1).
\end{equation}
Here $\sprod(s^2+s+1)=(t-1)^2$. The outer coefficients are units at this
prime. Multiplying the two cubics or taking a resultant gives
$|\operatorname{disc}D_*|=3^6\,31^2\,37^6\,53^4$.
Since $q\equiv1\bmod3$, only $31$ and $37$ can be exceptional.

\emph{Conjugation.}
For $q=7$ the monic normalization is rational by~\eqref{eq:Pk}. For $q>7$
it is real by~\eqref{eq:cleared} and~\eqref{eq:table}. Hence conjugation
permutes the monic factors. They are integral over the local discrete
valuation ring, so their coefficients lie in that ring. Conjugation acts
trivially on its residue field $\F_q$. Two distinct conjugate factors would
therefore reduce to the same nonconstant factor, contrary to squarefreeness
in~\eqref{eq:modq}. For $31$ and $37$ the eight tests at the end of
Section~\ref{sec:ordinaryq} give irreducibility, also for the other nonzero
multiples by Galois conjugacy.

\emph{Extension of the coefficient field.}
The extension $E_{q^a}/E_q$ is Galois of $q$-power degree. Its group acts transitively on the factors of each irreducible
polynomial after base change. Their number is a power of $q$ and at most
$6<q$, hence one.
\end{proof}

\paragraph{Factor labels.}
For fixed $d=q^a$ let $\nu_d$ record, modulo two, the multiplicity of each
monic irreducible $p\ne t$ over $E_d$ with $\bar p=p=p^\dagger$.
Its values lie in the direct sum of copies of $\F_2$ indexed by these factors.
Products give sums, units and norms give zero, and
$\nu_d(\bar F)=\nu_d(F)$. In particular $(t-1)^2$ contributes zero.

\begin{cor}\label{cor:label}
For $q\mid N_c$ identify $\F_q$ with the order-$q$ subgroup of $\Z/d$ by
multiplication by $q^{a-1}$. On either eigenline, the map taking a nonzero
$\chi$ to $\nu_d(\tD_{K_c,\chi})$ and zero to zero vanishes exactly at zero
and is unchanged by $\chi\mapsto-\chi$.
\end{cor}
\begin{proof}
The polynomials are real reciprocal up to units by the preceding calculations.
In particular factors exchanged by $\dagger$ have equal multiplicities.
If all fixed factors had even multiplicity, unique factorization would give a
norm by taking half of each fixed multiplicity and one member of each pair.
For $q>7$ this contradicts Proposition~\ref{prop:away}. For $q=7$ a norm
cannot have an odd-multiplicity unit-circle root, since $*$ fixes such roots.
Lemma~\ref{lem:reduction} keeps the detecting factor under the field extension
and ensures it is counted by $\nu_d$. Negating a character conjugates
coefficients while keeping $t$ fixed.
\end{proof}

\subsection{Removing two equal summands}
Suppose $U=\#_{i=1}^n K_{c_i}$ represents zero in $V$. Write $[U]=2y$
in $\CT$ and let $X$ represent $-y$. Thus $U\# X\# X$ is topologically slice. Fix a prime $q$ dividing at least one
$N_{c_i}$. Put $H=H(U)_{(q)}$, $W=H(X)_{(q)}$ and $G=H\oplus W\oplus W$,
where the subscript means the primary subgroup. Choose $d=q^a$ annihilating
$G$. Let $M$ be the $q$-part of the metabolizer of Theorem~\ref{thm:KL}
for this $d$. The primary decomposition is orthogonal, and the metabolizer
splits into its primary subgroups. Thus $M=M^\perp$ in $G$. All our
characters extend by zero on the other primary subgroups.

Over $\Z/d$, the two nontrivial cube roots $\lambda_+,\lambda_-$ lift uniquely
from $\F_q$, since the derivative is a unit at each root. They are reciprocal
and their difference is a unit. As $T-1$ is invertible, $T^2+T+1=0$ on $G$.
The idempotents
\[
              e_\pm=(T-\lambda_\mp)/(\lambda_\pm-\lambda_\mp)
\]
split each summand into two eigenspaces. They preserve every invariant
subgroup. The nonsingular linking form pairs each eigenspace only with the
opposite one, since $1-\lambda_\pm^2$ is a unit and $T$ is an isometry.
On $W$ let $J_0=e_+-e_-$. This is a $T$-equivariant anti-isometry by
bilinearity. Its graph $\Lambda=\{(0,w,J_0w):w\in W\}$ is isotropic
of order $|W|$ and hence is a metabolizer of $W\oplus W$.

\paragraph{Cancellation of metabolizers.}
Set $N=H\cap(M+\Lambda)$. By Kirk--Livingston
\cite[Theorem~3.7, pp.~846--847]{KM}, $N$ is a metabolizer of $H$.
Indeed, in their notation take $G_1=W\oplus W$, $G_2=H$,
$A_1=\operatorname{graph}(J_0)$ and $A=M$, permuting the summands.
Their $A_2$ consists of the $h$ with $(h,w,J_0w)\in M$ for some $w$.
This is exactly $N$. Both $M$ and $\Lambda$ are $T$-invariant, so $N$ is
also invariant. We only use isotropy, which follows directly by pairing
two such lifts in $M$ and cancelling their $W$-terms.

\begin{lem}[Matching the two restrictions]\label{lem:graph}
Fix $\sigma\in\{+1,-1\}$. Every nonzero eigencharacter
$\chi:H\to\F_q$ of eigenvalue $\lambda_\sigma\bmod q$ vanishing on $N$
extends, after embedding $\F_q$ in $\Z/d$, to an eigencharacter of $G$
vanishing on $M+\Lambda$. Its restrictions $\alpha,\beta$ on the two
copies of $W$ satisfy $\alpha=-\sigma\beta$. In particular
\begin{equation}\label{eq:labels}
      \sum_{i:\,\chi_i\ne0}\nu_d(\tD_{K_{c_i},\chi_i})=0 ,
\end{equation}
where $\chi_i$ is the restriction to the $i$th summand.
The same $N$ works for both choices of $\sigma$ and all such $\chi$.
\end{lem}
\begin{proof}
\emph{Extension.}
The inclusion of $H$ induces an injection $H/N\hookrightarrow G/(M+\Lambda)$.
Regard $\chi$ on this subgroup as taking values in $\tfrac1q\Z/\Z$.
Extend it over the quotient with values in $\QQZ$. To add a generator $x$,
let $m$ be its order modulo the current subgroup and choose $y$ with
$my=\chi(mx)$. Sending $x$ to $y$ gives a well-defined extension.
The order of the character may increase, but the quotient is killed by
our fixed $d$, so its image lies in $\tfrac1d\Z/\Z\cong\Z/d$.

\emph{A uniform sign.}
Pull the extension back to $G$ and precompose with $e_\sigma$.
This preserves vanishing on $M+\Lambda$, gives eigenvalue $\lambda_\sigma$
and leaves $\chi$ unchanged on $H$ since $\chi e_\sigma=\chi$.
Vanishing on the graph gives
\[
       \alpha(w)+\beta(J_0 w)=0\qquad(w\in W).
\]
Both restrictions vanish on $e_{-\sigma}W$, and $J_0$ acts on $e_\sigma W$
by the single sign $\sigma$. Hence $\alpha=-\sigma\beta$ on all of $W$.

\emph{Parity of the fixed factors.}
Changing the sign of a character conjugates the coefficients and leaves
$t$ unchanged, as is seen from $\D$ and $S$. Consequently the two copies
of $X$ have equal labels under $\nu_d$, including when both restrictions
are zero. Their sum is zero. The zero-character factors of $U$ are norms,
and the extra even power of $t-1$ also has zero label. Applying $\nu_d$ to
the norm in Theorem~\ref{thm:KL} and using~\eqref{eq:sum} proves~\eqref{eq:labels}.
\end{proof}

\section{Prime powers and individual parameters}\label{sec:finish}

\subsection{The size of the character space}
Write $d_q(B)=\dim_{\F_q} B/qB$ for a finite abelian $q$-group $B$.
It is also $\dim B[q]$ and is unchanged by Pontryagin duality.

\begin{lem}\label{lem:orders}
For each prime $q\equiv1\bmod3$ and each parameter $c$, put
$b_c=v_q(37N_c)$. Then $H(K_c)_{(q)}\cong(\Z/q^{b_c})^2$, with one cyclic
factor for each primitive cube eigenvalue.
\end{lem}
\begin{proof}
The two eigenspaces pair perfectly with one another by nonsingularity
and the idempotent splitting above. Thus their orders agree and each has
order $q^{b_c}$ by~\eqref{eq:order}. If $q\mid N_c$, their duals modulo $q$
each have dimension one by Proposition~\ref{prop:seven} or
\ref{prop:away}, so each is cyclic. In the remaining nontrivial case,
$q=37$ and $37\nmid N_c$, the order of each factor is already prime.
\end{proof}

In particular, to retain precisely the terms with $q^e\mid N_c$ use
\[
 h=h(q,e)=e+\mathbf 1_{\{q=37\}},\qquad
 b_c\ge h\ \Longleftrightarrow\ q^e\mid N_c .
\]
At $37$ the shift discards the common factor in~\eqref{eq:order}. For
instance, $N_5=19$ gives $b_5=1$ at $37$ and the first test uses $h=2$.

\begin{lem}[Scaling the linking form]\label{lem:layer}
Let $h\ge1$, $H_h=q^{h-1}H$, $N_h=q^{h-1}N$, and
$r=\#\{i:b_{c_i}\ge h\}$. Then
\[
 L_h=\Hom(H_h/N_h,\F_q)
\]
has dimension at least $r$. Pullback along multiplication by $q^{h-1}$
embeds it as a $T$-invariant space of characters of $H$ killing $N$ and
supported on the indicated $r$ summands.
\end{lem}
\begin{proof}
If $\ell$ denotes the linking form on $H$, define a new pairing on the
image by scaling $\ell$ once. Restriction of $\ell$ would scale it twice.
Explicitly,
\[
 \ell_h(q^{h-1}x,q^{h-1}y)=q^{h-1}\ell(x,y).
\]
This is well defined since the multiplier may be placed in either argument.
If the left entry pairs trivially with every right entry,
$\ell(q^{h-1}x,y)=0$ for all $y$, hence $q^{h-1}x=0$.
Since $N$ is isotropic, the formula gives $\ell_h(N_h,N_h)=0$.
Thus $N_h$ embeds via $\ell_h$ in the dual of
$H_h/N_h$. A subgroup of a finite abelian $q$-group needs at most as many
generators as the group, by considering $q$-torsion. Thus
\[
 2r=d_q(H_h)\le d_q(N_h)+d_q(H_h/N_h)
              \le 2d_q(H_h/N_h)=2\dim L_h .
\]
The first equality uses Lemma~\ref{lem:orders}. The pullback assertion follows
from surjectivity onto $H_h$ and the vanishing of multiplication on the other
summands. No assertion that $N_h$ is a metabolizer is needed.
\end{proof}

\subsection{Counting coordinates}
The following argument permits different polynomial labels at different
coordinates. Compare the odd-support arguments of
\cite[Lemmas~5.9, 5.11 and 5.14]{KM} and \cite[Lemma~4.2]{Ge}.

\begin{lem}\label{lem:code}
Let $C\subset\F_q^m$ be a linear subspace for $q$ odd. For each coordinate
let $g_i:\F_q\to A$ take values in an elementary abelian $2$-group, with
$g_i(-a)=g_i(a)$ and $g_i(a)=0$ exactly when $a=0$.
If $\sum_i g_i(v_i)=0$ for every $v\in C$, then
$\dim C\le\lfloor m/2\rfloor$.
\end{lem}
\begin{proof}
Let $u$ be a nonzero coordinate functional on $C$. Sum the identity on
the affine hyperplane $u=1$. A coordinate independent of $u$ has all values
equally often, so its terms cancel in opposite pairs. A zero coordinate
contributes nothing. A nonzero multiple $a u$ contributes $g_i(a)\ne0$,
since the hyperplane has odd cardinality. Thus each proportionality class of
nonzero coordinates contains at least two positions. One representative
from each class spans the coordinate restrictions, which span $C^\vee$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take $U$ and $X$ as in Lemma~\ref{lem:graph}. A prime not dividing any $N_c$
under consideration gives count zero. Otherwise take $h=h(q,e)$ as
above. Every surviving summand satisfies Corollary~\ref{cor:label}.

The two eigencomponents of $L_h$ embed separately in $\F_q^r$ by restriction
to the $r$ surviving summands, choosing a basis on each character line.
For either image the label functions of Corollary~\ref{cor:label}
satisfy the identity in Lemma~\ref{lem:code} by~\eqref{eq:labels}, including
the zero vector. The two eigenvalues split $L_h$. Hence
\[
        r\le\dim L_h\le 2\lfloor r/2\rfloor ,
\]
so $r$ is even. The last assertion follows as explained after the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The adjacent ordering is ribbon by Section~\ref{sec:fox}, and ribbon implies
smoothly slice, which implies topologically slice. A separated ordering is
$K_c$ up to the unoriented moves there. Its class is nonzero in $V$ by
Theorem~\ref{thm:B}, so it cannot be topologically slice in either orientation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Cancel pairs of identical terms in $V$. Assume some parameter in $\Ik$
remains, and apply the graph construction at seven. The other parameters
have zero $7$-primary part by~\eqref{eq:order}. The subgroup $N$ is proper
in $H$, since it is isotropic and the nonzero group $H$ has nonsingular
linking form. Thus $H/N$ has a nonzero character over $\F_7$. Its character
space is invariant and splits, so we can take a nonzero eigencharacter.

Choose a nonzero restriction with parameter $c$. By
Proposition~\ref{prop:seven} and Lemma~\ref{lem:sevenfixed}, its polynomial
has a factor over $E_d$ counted with odd multiplicity by $\nu_d$.
No other remaining parameter has this factor, by the coprimality in
Proposition~\ref{prop:seven}. Its coordinate in~\eqref{eq:labels} is one,
a contradiction.
\end{proof}

\subsection{Prime-power coordinates}
\begin{rem}[What the tests distinguish]\label{rem:limits}
On the span of the $\kappa_c$ in $V$, the prime-power coordinates together
with the individual coordinates for $\Ik$ are well defined. The prime
coordinates alone map this span onto $\bigoplus_{q\equiv1\bmod3}\F_2$,
where $q$ runs over primes. Indeed $N_{15}=13^2$ gives the $13$-coordinate
alone and $N_{11}=7\cdot13$ then gives $7$ by addition. For $q>13$, the two
solutions to $3c^2+1=0\bmod q$ are opposite. Existence follows from the
primitive cube roots in $\F_q$. Exactly one representative in $(0,q)$ is odd.
It is at least five, and $N_c<q^2$, so all other prime factors are smaller.
Induction gives the assertion.

Theorems~\ref{thm:B} and~\ref{thm:C} alone miss a five-term sum.
For $c=5,7,79,141,223$ the values of $N_c$ are respectively
\[
  19,\quad 37,\quad 31\cdot151,\quad 13\cdot31\cdot37,\quad 13\cdot19\cdot151 .
\]
Every prime occurs twice, with exponent one, and $7$ is absent. In the
next section we distinguish the two occurrences of $13$.
\end{rem}

\section{Separating the two residue classes}\label{sec:residues}
For a prime $q\equiv1\bmod3$, the congruence $3a^2+1=0$ in $\F_q$
has two roots. A count in Theorem~\ref{thm:B} combines these roots.
We will separate them whenever the polynomial factors for one root
are disjoint from those for the other, for each fixed eigenvalue.
Let $\mathcal Q$ consist of the seventeen primes $q$ in Table~\ref{tab:fields}.

\begin{prop}[Residue counts]\label{prop:residue}
If $\sum_i\kappa_{c_i}=0$ in $V$, then for each $q\in\mathcal Q$, each
$e\ge1$ and each of the two roots $a\in\F_q$,
\begin{equation}\label{eq:split}
 \#\{i:q^e\mid N_{c_i},\ c_i\equiv a\pmod q\}\equiv0\pmod2.
\end{equation}
\end{prop}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrr@{\qquad\qquad}rrr@{\qquad\qquad}rrr@{}}
\toprule
$q$&$r$&$z$&$q$&$r$&$z$&$q$&$r$&$z$\\
\cmidrule(r){1-3}\cmidrule(lr){4-6}\cmidrule(l){7-9}
13&53&16&67&1609&173&157&1571&1024\\
19&191&69&73&439&64&199&5573&765\\
31&311&91&79&317&16&223&2677&1419\\
37&149&16&97&1553&310&277&7757&4471\\
43&431&162&109&1091&1024&421&11789&11715\\
61&367&64&151&2417&277&&&\\
\bottomrule
\end{tabular}
\caption{For each $q$, reduce $\zeta_q$ to $z$ of order $q$ in $\F_r$.
One reduction works for both eigenvalues and all nonzero multiples.}
\label{tab:fields}
\end{table}

\begin{proof}
\emph{One representative per residue.}
Fix one primitive cube root $\lambda\bmod q$. Since $f_{-c}=g_c$
and $f_c+g_c=1+\lambda\ne0$, the two roots give opposite cases of
\eqref{eq:lines}. Changing $\lambda$ interchanges the cases.
Take the least odd $c\ge5$ representing each root. Equation~\eqref{eq:color}
depends only on the residue. For a nonzero solution the color differences
in boxes $0,2$ are nonzero. In each of these boxes $I-D_i$ is invertible
and $D_i^q=I$. Any other permitted representative differs by a multiple
of $2q$, so $h_i$ changes by a multiple of $q$. Thus $D_i^{h_i}$ and
$L_{h_i}(D_i)$ in~\eqref{eq:fox} are unchanged.

\emph{Coprimality across the two lists.}
For each triple in Table~\ref{tab:fields}, check primality of $q,r$
and $z\ne1$, $z^q=1$ in $\F_r$. For each $\lambda$ and residue class solve
\eqref{eq:color} by elimination, set the free coordinate to one, and take
all $q-1$ nonzero multiples. Form the $27$ by $27$ minor~\eqref{eq:fox}
and evaluate its determinant at $t=0,1,\ldots,9$. Even before eliminating
the common column, at most one row per block involves $t$, linearly.
The degree is at most nine, so these ten distinct evaluations determine it.

In all $4\sum_{q\in\mathcal Q}(q-1)=8\,160$ cases the degree is eight,
division by $(t-1)^2$ is exact and the constant term is nonzero. Make each
quotient monic and discard duplicates within each list. For each fixed
$(q,\lambda)$ take the gcd of every pair with one entry from each list.
All $24\,024$ gcds are one (\texttt{ResidueCheck.py}). The quotients
before normalization have integral cyclotomic coefficients and retain
their degrees. Thus every cross resultant is nonzero in characteristic
zero and remains nonzero over $E_d$. No condition on common factors
within a list is required.

\emph{Projection and dimension.}
Use $h=h(q,e)$ and write $r_1,r_2$ for the sizes of the two residue
groups among the surviving coordinates. In the eigencomponent $L_h^\sigma$
of Lemma~\ref{lem:layer}, let $C_{\sigma,j}$ be the image of restriction
to group $j$, after choosing bases for the character lines.
The two groups have disjoint factor supports by coprimality. Thus each
group separately has zero label sum in~\eqref{eq:labels}. For a vector
in a projected image choose any preimage in $L_h^\sigma$ and apply this
identity. It holds also at zero. By Corollary~\ref{cor:label} and
Lemma~\ref{lem:code}, $\dim C_{\sigma,j}\le\lfloor r_j/2\rfloor$.
The two projections together are injective on each eigencomponent, giving
\[
 r_1+r_2\le\dim L_h
 \le\sum_{\sigma=\pm}\sum_{j=1}^2\dim C_{\sigma,j}
 \le 2\big(\lfloor r_1/2\rfloor+\lfloor r_2/2\rfloor\big).
\]
Equality forces both $r_1$ and $r_2$ to be even.
\end{proof}

\begin{ex}[The prime $13$]\label{ex:thirteen}
Write $(A,B,C)$ for the sextic with ascending coefficients
$(1,A,B,C,B,A,1)$. At $(q,r,z)=(13,53,16)$ and $\lambda=3$, the two
lists after removing repeats are
\[
\begin{array}{c|cc}
 c\bmod13 &\multicolumn{2}{c}{(A,B,C)}\\ \hline
 11 &(27,37,37)&(42,3,52)\\
 2 &(41,5,14)&(41,39,20).
\end{array}
\]
At $\lambda=9$ the rows interchange. To check all four pairs by hand,
write each sextic as $t^3g(t+t^{-1})$, where
$g(u)=u^3+Au^2+(B-3)u+C-2A$. For a cubic from the first row and one
from the second, the matrix of resultants modulo $53$ is
$\left(\begin{smallmatrix}29&26\\31&31\end{smallmatrix}\right)$.
All four entries are nonzero. Among the parameters in
Remark~\ref{rem:limits}, only $141$ and $223$ contribute at $13$.
Their residues are $11$ and $2$. Thus~\eqref{eq:split} gives
\[
   \kappa_5+\kappa_7+\kappa_{79}+\kappa_{141}+\kappa_{223}\ne0
   \quad\text{in }V.
\]
\end{ex}

\subsection{A finite independence result}
For $S\subseteq\mathcal Q$ give $c$ a column $v_S(c)$ over $\F_2$.
For every prime power $q^j\mid N_c$, $j\ge1$, put a one in row
$(q,j,c\bmod q)$ if $q\in S$, and in row $(q,j,0)$ otherwise.
For $c\in\Ik$ also put a one in row $(0,c,0)$. All other entries are zero.
Theorems~\ref{thm:B} and~\ref{thm:C} and Proposition~\ref{prop:residue}
show that $\kappa_c\mapsto v_S(c)$ defines a linear map on the span of
the classes in $V$.

\begin{cor}\label{cor:finite}
The $490$ classes $\kappa_5,\kappa_7,\ldots,\kappa_{983}$ are linearly
independent in $V$.
\end{cor}
\begin{proof}
Consider a relation $\sum_c x_c v_{\mathcal Q}(c)=0$ over these indices.
A row meeting only one remaining column forces its coefficient to be zero.
At each step remove all columns so identified, counting each column once.
The successive counts are
\[
                      418,\ 31,\ 10,\ 5,\ 5,\ 4,\ 2,\ 1 .
\]
For an explicit way to reproduce this calculation, list the $N_c$.
For each prime power up to $N_{983}$ visit its multiples on the list,
placing $c$ in the prescribed row. Add the rows for $\Ik$. Intersect each
row with the remaining indices before each step
(\texttt{RankCheck.py}).

The fourteen remaining columns have twelve rows of size two. Joining
the two parameters in each such row forces equal coefficients on each
of the two connected components
\[
 \{23,41,817\},\qquad
 \{5,9,19,33,37,119,223,427,561,741,827\}.
\]
For a check on the two components, the following rows give spanning
trees. Each pair $(q,a)$ denotes the row $(q,1,a)$ on the remaining set.
\[
\begin{array}{c|l}
\text{Component}&(q,a)\\ \hline
\text{First}&(97,41),(397,0)\\
\text{Second}&(19,5),(19,14),(43,10),(43,33),(61,9),\\
             &(67,25),(79,37),(151,72),(157,113),(271,0).
\end{array}
\]
Call the common coefficients $x$ and $y$, respectively. The rows
$(13,1,11)$ and $(13,1,2)$ meet respectively
$\{37,427,817\}$ and $\{41,119,223,561\}$. Thus $x+2y=x+3y=0$,
so $x=y=0$. Independence of the columns proves the result.
\end{proof}

\begin{rem}[Adding larger parameters]\label{rem:union}
The $490$ classes remain independent after adjoining all the classes of
Corollary~\ref{cor:big} with $c>983$ and all $\kappa_c$ with $c>983$ for which
$q^e\mid N_c$ and $2q^e>c-5$ for some $q\in\mathcal Q$ and $e\ge1$.
Indeed, discard paired terms and use Theorem~\ref{thm:C}. For the largest
remaining $c>983$ the proof of Corollary~\ref{cor:big} applies if $q^e>c$.
In the new case, \eqref{eq:split} would require some $5\le b<c$ in the
same residue class with $q^e\mid N_b$. Since $q\nmid c+b$, we have
$q^e\mid c-b$, so $2q^e\le c-b\le c-5$, a contradiction.
\end{rem}

\paragraph{Limits of these coordinates.}
Read columns in increasing order of odd $c$, starting at five.
Binary elimination gives the following comparison.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Split primes $S$ & Independent initial columns & Last $c$ & First dependent column at $c$\\
\midrule
$\varnothing$ &109&221&223\\
$\{13\}$ &161&325&327\\
$\mathcal Q$ &490&983&985\\
\bottomrule
\end{tabular}
\end{center}
For $S=\mathcal Q$, the columns indexed by
\[
             5,7,9,23,41,79,119,141,377,511,817,985
\]
sum to zero. Direct counting gives the same zero sum even if one formally
splits every prime in their support by residue. This arithmetic identity
leaves open whether the corresponding sum of classes vanishes in $V$.
In particular, independence of the full family remains open here.

\clearpage
\subsection{Independent checks of the residue calculation}\label{sec:checksplit}
The file \texttt{ResidueCheck.py} constructs the minors in
Proposition~\ref{prop:residue} directly. The $68$ multisets of monic
sextics, indexed by prime, eigenvalue and residue, agree including
multiplicities with the specializations of the two Laurent tables.

For an independent check, \texttt{TableCheck.py} starts from the two
Laurent tables without forming the Fox matrices. For fixed $\lambda$ the simultaneous Galois action normalizes
the scalar on A to one, while the scalar on B still ranges through
$\F_q^\times$. For each resulting pair reduce in the field specified in
that file, which can differ from Table~\ref{tab:fields}. Pass to the
monic cubics $g,h$ from Example~\ref{ex:thirteen}. The determinant of
multiplication by $h$ on $\F_r[u]/(g)$ is nonzero in all
$2\sum_{q\in\mathcal Q}(q-1)=4\,080$ cases. A common nonzero root of the
sextics would yield a common root of these cubics.

For the rank comparison both scripts reduce binary columns by earlier
ones with the same leading position until a new pivot or zero occurs.
They use bit vectors and symmetric differences of sets respectively.
The file \texttt{RankCheck.py} verifies the proof of
Corollary~\ref{cor:finite} separately by sieving and removing forced zeros.
The twelve indices at $985$ give a dependence among $491$ columns in
$582$ nonempty rows. The file \texttt{extra.py} checks the unsplit ranks
at $221$ and $223$ and both weight products in Table~\ref{tab:weights}.

\par\medskip\phantomsection

\clearpage
\appendix
\section{Computational proof and verification}\label{app:checks}
\small
\noindent\textcolor{accent}{\small\bfseries EXACT COMPUTATIONS}
\par\medskip
The unbounded part of Proposition~\ref{prop:away} uses the Laurent identities
\eqref{eq:table} and Table~\ref{tab:weights}. The bounded part requires a
witness for each of $48+492$ pairs of a case and a root at the specified
primes. The eight further specializations concern Lemma~\ref{lem:reduction}.
All these computations use integers or finite fields.

\paragraph{Expansion.}
The file \texttt{verify.py} forms $E$ from~\eqref{eq:lines} and~\eqref{eq:fox}.
For the first $s$ rows, store the signed sum $D_I$ of partial products using
column set $I$, initially $D_\varnothing=1$. For every $j\notin I$ add
\[
       (-1)^{\#\{i\in I:i>j\}}D_I E_{s+1,j}
\]
to the entry for $I\cup\{j\}$ at the next level. This counts each permutation
once with the sign of its inversions. A partial product missing a column
that never appears again cannot contribute. Exponents $(i,j,l)$ are packed
as $i+8192j+8192^2l$. Summing rowwise maxima of absolute exponents bounds
all partial products by $(51,51,9)$ in A and $(305,305,9)$ in B, so decoding
is unique. Exact division by $1-2t+t^2$ in each lattice position leaves zero
remainder. The two determinants have $1\,219$ and $8\,015$ monomials.
The quotients have $169$ and $1\,435$ lattice positions, respectively.
The program checks both symmetries and performs the integer convolutions.
The bound $n(i,j)\ge3\max(i^2,j^2)/4$ justifies the weight enumeration.

\paragraph{Witnesses and independent computations.}
For each required pair the search tries primes $r=1+2mq\le100000$ in
increasing order. It takes the first nonidentity $(r-1)/q$-th power $z$
from bases $2,\ldots,r-1$ and tries $z^j$, $1\le j\le\min(q-1,40)$.
Failure to find a witness stops the run. The largest primes used in A and B
are $2749$ and $99391$. The file \texttt{factorcheck.py} independently
enumerates the required indices, factors every specialization and tests
all subset sums of the factor degrees. The extra eight tests and the
discriminant are in \texttt{ambient.py}.

A second computation in \texttt{independent.py} uses the $27$ by $27$ matrix.
It clears the two denominators in each variable row, then uses fraction-free
Bareiss elimination over $\Z[X,Y,t]$ after monomial shifts. Each variable
box contributes $\det(I-D_i)^2$ in this procedure. Removing the extra copy
relative to~\eqref{eq:cleared} gives identical Laurent coefficients.
This checks the algebra independently of the packed expansion, with the
same diagram convention and character formulas.

\texttt{crosscheck.py} propagates signed braid crossings individually for
odd $5\le c\le45$. It checks $900$ determinant evaluations away from seven
and $30$ evaluations for the five-stranded example of \cite[\S11]{HKL}.
The file \texttt{check7.py} verifies the four symbolic determinants indexed
by $r=1,2$ and $\lambda=2,4$ and $432$ more signed-crossing evaluations.
These samples do not supply the universal quantifiers in the theorems.

The independent computations for Proposition~\ref{prop:residue} and
Corollary~\ref{cor:finite} are detailed in Section~\ref{sec:checksplit}.

\paragraph{Reproduction.}
The companion archive \texttt{Paper5-Supplement-v2.zip} is available at
\url{https://github.com/Yukun-Ge/Nine-Stranded-Pretzels}.
Its SHA-256 digest is
\begin{center}\footnotesize\ttfamily
e46b06d3c8dcda1ae9a6e7f5eab5bd77b7a795a0aa1fd7780d9ec56ff59cf3b6
\end{center}
From its root run \texttt{python3 replay.py} with the versions in
\texttt{requirements.txt}. This regenerates the tables before comparison.
Run \texttt{python3 negative.py} for the coefficient mutation test and
\texttt{bash audit.sh} for the Lean checks using Lean 4.19.0.

\clearpage
\section{Scope of the Lean results}\label{app:lean}
\noindent\textcolor{accent}{\small\bfseries PROOF CORRESPONDENCE}
\par\medskip
The project uses Lean 4.19.0 and its standard library. The files
\texttt{Types.lean} and \texttt{Statements.lean} check theorem types and
list dependencies. \texttt{Audit.lean} traverses the imported project
modules. The audit covers $229$ theorem declarations in nine modules,
including generated lemmas. We inspect $38$ named statements separately.

\paragraph{Affine sums and counting.}
In \texttt{Nine.Codes}, \texttt{noSingleton} proves the cancellation in
Lemma~\ref{lem:code} by reflecting the affine hyperplane about a point
where the other coordinate vanishes. Opposite values cancel in pairs.
The theorem \texttt{compress} gives a determining list of at most half the
original length. For Theorem~\ref{thm:B}, apply \texttt{evenBlocks} to
one block of two lists, one in each eigenvalue. The external inputs are
the two label identities of Lemma~\ref{lem:graph}, joint separation on
$L_h$ and the size bound of Lemma~\ref{lem:layer}. The module
\texttt{Nine.Example} realizes equality over $\F_3$.

\paragraph{Residue classes.}
In \texttt{Nine.Residue}, \texttt{splitLaw} separates a label identity
given disjoint supports. The theorem \texttt{evenResidues} uses this twice,
once per eigenvalue, to deduce evenness for each residue under the joint
separation and size hypotheses. The coprimality tests remain external.
The theorem \texttt{witness} checks the two singletons at $13$ in
Example~\ref{ex:thirteen}. In \texttt{Nine.Core}, \texttt{coreEven}
recomputes the fourteen specified row supports on the remaining indices
in Corollary~\ref{cor:finite} and proves that the resulting parity equations
force every coefficient to vanish. The removal of $476$ columns
is checked in Python.

\paragraph{Linking and the graph.}
The module \texttt{Nine.Linking} proves descent, separation and isotropy
under a scaling map with the two adjointness identities, as well as the
elementary inequality at the end of Lemma~\ref{lem:layer}. It does not
construct the finite abelian groups or their duals.
The module \texttt{Nine.Ambient} derives the anti-isometry identity from
complementary projections and vanishing same-space pairings. It proves
isotropy of the intersection, extension given quotient data and the
homomorphism extension property of the target, and the uniform sign after
projection. For the last step the projector is required to preserve $M$.
A separate lemma verifies this for a polynomial of the form $C(T-L)$ under
the stated closure laws.

\paragraph{Arithmetic.}
\texttt{Nine.Signs} checks the choice of $k$ and sign inequalities for the
centered cubic product. \texttt{Nine.Cubing} checks the shorter sign test
in~\eqref{eq:trace} and explicit B\'ezout identities in coefficient-list
arithmetic, including squarefreeness at seven. The interpretation of the
lists as polynomials and the lifting of roots are mathematical arguments
in the text.

\paragraph{Exceptional primes.}
For each row $[a,b,c,d']$ of the last table in Section~\ref{sec:ordinaryq},
write $H(t)=t^3g(t+t^{-1})$ where
$g(u)=au^3+bu^2+(c-3a)u+d'-2b$.
The module \texttt{Nine.Exceptional} verifies that $g$ has no root in $\F_r$
and that $g(2)g(-2)$ is a nonsquare, with values $1271,244,12,32$ in table
order. Thus $g$ is irreducible. For a root $u$ in the cubic extension,
the norm of $u^2-4$ is $g(2)g(-2)/a^2$, so $u^2-4$ is a nonsquare there.
A root of $t^2-ut+1$ has degree six over $\F_r$. This last field argument
and the derivation of the input rows are outside the Lean certificate.

\paragraph{Verification boundary.}
The application to actual covers, the linking and module
decompositions, the norm obstruction, the Fox computations and the passage
from polynomial factors to labels remain outside these checked statements.
No main theorem has been formalized end to end.

\par\medskip
\phantomsection\pdfbookmark[1]{Use of generative AI}{aitools}
\noindent\textbf{Use of generative AI.}
OpenAI's ChatGPT developed and reviewed mathematical arguments, including
the passage to arbitrary doubles, wrote and tested the Python and Lean code,
prepared both figures, and drafted and revised the manuscript. An AI-assisted
review proposed separating the two residue classes. This revision includes
that argument, a second finite check and a separate rank certificate. Computer checks cover the specific computations and
formal statements described above and do not constitute independent human
verification.
\end{document}